\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=23mm,vmargin=25mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\title{Exact common lengths on $K_{2,3}$ with fixed energy splits}
\author{Shichu Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Three paths join two vertices. Each path contributes the same phases to the two cycles that contain it. We determine all common lengths under this constraint. At most nine cubic and six linear equations give every endpoint. A construction by planar rotations recovers the phases even at a multiple root. A rational example has an endpoint of degree three.
\end{abstract}
\section{The simultaneous problem}
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(128,68)
\put(4,32){\makebox(0,0){$A$}}
\put(124,32){\makebox(0,0){$B$}}
\put(64,60){\makebox(0,0){$1$}}
\put(64,32){\makebox(0,0){$2$}}
\put(64,4){\makebox(0,0){$3$}}
\put(12,34){\line(2,1){46}}\put(12,32){\line(1,0){46}}\put(12,30){\line(2,-1){46}}
\put(70,57){\line(2,-1){46}}\put(70,32){\line(1,0){46}}\put(70,7){\line(2,1){46}}
\end{picture}
\end{center}

Choosing two paths gives a four-cycle. For instance, $A \to  1 \to  B \to  3 \to  A$ measures $L_{1 3}$. The same path 1 also occurs in the measurement of $L_{1 2}$.

Orient the paths $A \to  i \to  B$ for $i=1,2,3$. Fix $p \in (0,1)^3$ and write

\[a_i=p_i, \quad b_i=1-p_i, \quad d_i=a_i^2+b_i^2, \quad q=1-L/2.\]

Each edge on path $i$ has unit energy split into $a_i,b_i$ at the two frequencies. Successive amplitudes multiply, so the path has moduli $a_i,b_i$. Its phases are $\theta_i,\phi_i$ modulo $2 \pi$. Let $\mathcal{L}(p)$ consist of the $L$ for which a single choice with $\theta_1=\phi_1=0$ satisfies, for every $1\le i<j\le 3$,

\begin{equation}a_i a_j \cos(\theta_i-\theta_j)+b_i b_j \cos(\phi_i-\phi_j)=q.\end{equation}

\textbf{Theorem 1.} Put $S=\sum_{i=1}^3 a_i^2/d_i$.

If $1\le S\le 2$, then $\mathcal{L}(p)$ is one closed interval containing $2$. Otherwise it is two disjoint closed intervals separated by an open gap containing $2$. Every component has positive length.

\textbf{Theorem 2.} Over $\mathbb{Q}(p_1,p_2,p_3)$ each endpoint has degree at most three. The tests in Sections 2 to 4 give all endpoints by real root selection and comparisons, including repeated parameters and singular branches.

\textbf{Theorem 3.} For every $L \in \mathcal{L}(p)$ one can recover both triples of unit vectors by arithmetic, comparisons and successive real roots of degree at most four over the current field, starting from $\mathbb{Q}(p_1,p_2,p_3,L)$. Angles are read from these vectors.

The proofs for (1) are self-contained. Section 8 states separately the inputs for interpreting $L$ as a second cohomology length in synthetic arithmetic cohomology.

\section{The interval before the rank constraints}

Write $D_c=\operatorname{diag}(c_1^2,c_2^2,c_3^2)$, $D=D_a+D_b$. Let $M(q)$ have diagonal $d_i$ and all off-diagonal entries $q$. Write $P_c$ for the real symmetric positive semidefinite matrices with diagonal $c_i^2$. Define

\begin{equation}I=\{q \in \mathbb{R} : M(q)=X+Y, \quad X \in P_a, \quad Y \in P_b\}.\end{equation}

A matrix in $P_c$ is a Gram matrix of three vectors of lengths $c_i$. They fit in a plane exactly when it is singular. Indeed the entries are dot products, and the least dimension is the rank by orthogonal diagonalization. Hence (1) asks for (2) with \emph{both} matrices singular. Each $P_c$ is convex and compact since $\lvert X_{i j}\rvert \le c_i c_j$ for $X \in P_c$. Thus $I=[l,u]$ is compact and convex. At zero take $D_a,D_b$, both positive definite. Small changes to the off-diagonal entries of one preserve positivity, so $l<0<u$.

\subsection*{Four signs test strict containment}

For $c=a,b$ put

\begin{equation}\mathcal{V}_c=\{(c_1, \pm  c_2, \pm  c_3)^T\}, \quad G_c=\{q : M(q)-s s^T \succ  0 \quad \forall s \in \mathcal{V}_c\}.\end{equation}

The signs are independent. For $Z \in P_c$ and every real $v$,

\begin{equation}v^T Z v \le \left(\sum_i c_i \lvert v_i\rvert\right)^2 = \max_{s \in \mathcal{V}_c} (v^T s)^2.\end{equation}

The bound follows term by term. Choosing the signs of $v_i$ up to a global flip attains it. Thus $q \in G_c$ precisely when $M(q)-Z$ is positive definite for every $Z \in P_c$. Such $q$ preclude (1). Section 5 proves the converse constructively, giving

\begin{equation}\mathcal{L}(p)=\{2-2q : q \in I \setminus (G_a \cup G_b)\}.\end{equation}

\subsection*{Which gap occurs?}

Each $G_c$ is open and convex. If $q \in G_c$, conjugate $M(q)$ by all diagonal sign matrices. For fixed $s$, each conjugate minus $s s^T$ is positive definite by sign invariance. Averaging gives $D-s s^T \succ  0$. Thus a nonempty $G_c$ contains zero. Conjugating by $D^{-1/2}$ leaves the identity minus $v v^T$ with $v=D^{-1/2}s$. Positivity is equivalent to $\lVert v\rVert ^2=\sum_i c_i^2/d_i <1$. The two sums are $S$ and $3-S$. Thus $G_a$ occurs for $S<1$ and $G_b$ for $S>2$, each only then. At equality there is no strict containment.

Even for $q$ in the closure of $G_c$, (4) gives $M(q)-D_c \succeq  0$ by continuity. In (2) we may perturb the positive definite summand $D_c$, so this closure lies in $(l,u)$. Consequently both surviving intervals have positive length.

\section{A finite list of endpoint candidates}

A symmetric matrix with diagonal $h_i$ and off-diagonal entries $(x,y,z)$ in the order $(12,13,23)$ has determinant

\begin{equation}h_1 h_2 h_3+2x y z-h_1 z^2-h_2 y^2-h_3 x^2.\end{equation}

Put $F(q)=\det M(q)$ and $F_s (q)=\det(M(q)-s s^T)$ for $s \in \mathcal{V}_a \cup \mathcal{V}_b$. Counting repeats, all nine cubics have leading coefficient $2$. Use all principal minors to test positive semidefiniteness. Keep a pair $(X,Y)$ for each accepted candidate. In any such decomposition, $\ker M=\ker X \cap  \ker Y$ by nonnegativity of both quadratic forms.

\subsection*{A. One rank-one summand}

For each real root of $F_s$ keep $q$ if $M(q)-s s^T \succeq  0$. Use $s s^T$ in the family of $s$ and the residual in the other. If the families coincide, either order works. Both are singular.

\subsection*{B. A common kernel with full support}

For each real root of $F$ with $M(q) \succeq  0$ of rank two, take a nonzero kernel vector $w$ from a column of $\operatorname{adj} M(q)$. If $w_k=0$, the other two components force the same pair of vectors to be collinear in both summands, with the same relative sign. Leave this to C. Otherwise form $Z_c$ for $c=a,b$ with diagonal $c_i^2$ and

\begin{equation}(Z_c)_{ij}=\frac{c_k^2 w_k^2-c_i^2 w_i^2-c_j^2 w_j^2}{2 w_i w_j}, \qquad \{i,j,k\}=\{1,2,3\}.\end{equation}

Keep $q$ exactly when both $Z_c \succeq  0$. Indeed $Z_c w=0$ gives (7) uniquely by multiplying row $i$ by $w_i$ and adding two rows minus the third. By the same uniqueness, $Z_a+Z_b=M(q)$. Rank one for $M$ is covered by A whenever it is feasible, since both summands then have range in the same line.

\subsection*{C. A saturated pair}

For $i<j$ and $\sigma=\pm  1$ test $q=\sigma(a_i a_j+b_i b_j)$. With $k$ the remaining index, keep it if the following system has a solution in $[-1,1]^2$:

\begin{equation}\begin{pmatrix}a_i a_k&b_i b_k\\ a_j a_k&b_j b_k\end{pmatrix} \begin{pmatrix}\alpha\\ \beta\end{pmatrix} = \begin{pmatrix}q\\ \sigma q\end{pmatrix}.\end{equation}

In the first plane use directions $(1,0)$, $(\sigma,0)$, $(\alpha,\sqrt{1-\alpha^2})$ in order $i,j,k$, and use $\beta$ in the second. Necessity follows from equality in both pair bounds. If the rows coincide, require equal right sides, then take $\alpha=\beta=q/(a_i a_k+b_i b_k)$ and require modulus at most one, since this is a weighted average of any feasible pair. The coefficient determinant is $a_k b_k (a_i-a_j)$, so all other cases have a unique solution.

\section{Why the list is exhaustive}

\textbf{Outer endpoints.} Fix $q=l$ or $q=u$ and any decomposition (2). If one summand were positive definite, changing all its off-diagonal entries by the same small amount of either sign would extend $I$. Thus both are singular. Positive diagonals exclude rank zero and a rank-one summand gives case A.

Suppose now both ranks are two. Let $w,z$ span the kernels of $X,Y$. For a triple $h$ let $H(h)$ be symmetric with zero diagonal and off-diagonal entries $h$. Put

\begin{equation}n(w)=(w_1 w_2,w_1 w_3,w_2 w_3), \quad w^T H(h)w=2 n(w) \cdot h .\end{equation}

Neither normal vanishes since a kernel vector supported on a single coordinate contradicts a positive diagonal. If $n(w) \cdot h>0$, then $X+t H(h) \succ  0$ for all sufficiently small $t>0$. Indeed $\operatorname{adj} X=\kappa w w^T$ for $\kappa>0$, by diagonalization. Hence the determinant has positive derivative $2 \kappa n(w) \cdot h$ at zero, and the two positive eigenvalues stay positive.

Unless $n(w)$ and $n(z)$ are positive multiples, take $h$ to be the first unit normal minus the second. Its dot products with the two normals have signs $+,-$. Perturbing $X,Y$ by $+t H(h),-t H(h)$ makes both positive definite at the same $q$, a contradiction. There are just two possibilities left.

\emph{Three nonzero products.} The ratios $w_i/z_i$ have equal pairwise products, hence are equal. The kernels coincide. The sum has the same kernel, so B recovers both matrices.

\emph{One nonzero product.} Both kernel vectors are supported on the same pair $i,j$. The corresponding Gram vectors are collinear, with relative sign $-\operatorname{sgn}(w_i w_j)$ in the first plane and $-\operatorname{sgn}(z_i z_j)$ in the second. Positive proportionality makes these signs equal, giving C. Exactly two nonzero products are impossible.

Every retained value is feasible, and both outer endpoints occur. Take the minimum and maximum of the retained list for $l,u$. When $G_c$ is nonempty, its endpoints are the closest negative and positive real roots to zero among the four $F_s$ for $s \in \mathcal{V}_c$.

Indeed the four residuals start positive definite at zero. In either direction the first singularity ends strict positivity, even at a repeated root. Convexity prevents reentry and boundedness ensures a first root. Equation (5) reverses the endpoint order. The list uses at most nine cubics and six linear equations over the stated field. Each accepted endpoint comes from one polynomial, so selecting it does not increase its degree. \unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill$\square$

\subsection*{Returning to lengths}

When no gap occurs the answer is $[2-2u,2-2l]$. With an excluded interval $(g_-,g_+)$ in $q$, the full answer is

\[[2-2u,2-2g_+] \cup [2-2g_-,2-2l].\]

\section{Constructing the two sets of phases}

Take $q \in I \setminus (G_a \cup G_b)$. At $l,u$ use the stored witnesses. At a gap endpoint at least one residual $M(q)-s s^T$ is singular and positive semidefinite by continuity, giving A. The construction below works throughout $(l,u)$ outside the gap, including all threshold cases.

\subsection*{1. Reach the first singular matrix}

Obtain $X_0,Y_0 \succ  0$ at $q$ by interpolating from $D_a,D_b$ at zero toward the stored endpoint of the same sign with weight $q/u$ or $q/l$ on that endpoint. For $q=0$ take the diagonal pair. Choose $s \in \mathcal{V}_b$ with $M(q)-s s^T$ not positive definite, possible since $q \notin  G_b$. Set

\begin{equation}Y(t)=(1-t)Y_0+t s s^T, \quad X(t)=M(q)-Y(t), \quad 0\le t\le 1 .\end{equation}

Stop at the least positive root of $\det X(t)$ in this segment. It exists by eigenvalue continuity, and the polynomial has degree at most three with positive constant term. Here $X$ is singular positive semidefinite, and $Y$ stays positive definite unless $t=1$, in which case we are done.

\subsection*{2. Keep the first singular while moving the second}

Factor $X$ into planar vectors of lengths $a_i$, fixing the first direction at $(1,0)$. Since $q \notin  G_a$, choose $r \in \mathcal{V}_a$ with $M(q)-r r^T$ not positive definite. Rotate directions 2 and 3 in turn to $(r_i/a_i,0)$. For unit directions $v,w$ that are not antipodal, use

\begin{equation}h=t\,\frac{\det(v,w)}{1+v\cdot w}, \quad v(t)=\frac{(1-h^2)v+2hJv}{1+h^2}, \quad J(x,y)=(-y,x).\end{equation}

Here $0\le t\le 1$ and $\det(v,w)$ uses columns. Since $(1-h^2)^2+4h^2=(1+h^2)^2$, the moving vector has norm one. Substitution gives $v(1)=w$. For antipodes go via $J v$, so at most four arcs are needed in total. Along each arc the Gram matrix $X$ stays singular. Only two upper off-diagonal entries of $Y=M(q)-X$ vary, each with quadratic numerator and denominator $1+h^2$. Thus $(1+h^2)^2 \det Y$ has degree at most four by (6).

Stop at the first zero, checking every real root on each successive arc. Such a zero occurs by the final choice of $r$. Each arc reached starts with $Y \succ  0$, so its polynomial is nonzero. At the first zero $Y$ is still positive semidefinite. This proves (5) and finishes the interval classification.

\textbf{Reading directions.} For either singular Gram matrix $Z \in P_c$, place vector 1 at $(c_1,0)$. The first coordinates are $Z_{1 i}/c_1$. Subtract their outer product from $Z$. The remainder is the Schur complement padded with a zero row and column, hence positive semidefinite of rank at most one. Divide a nonzero column by the square root of its diagonal pivot, or take zeros if it vanishes. These are the second coordinates. Divide by $c_i$ to get unit vectors. Their two sets of dot products, scaled back by the lengths, sum to the entries of $M(q)$, and both first directions are $(1,0)$. \unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill$\square$

\section{An asymmetric example with a cubic endpoint}

For $p=(1/5,1/2,2/3)$, let $r$ be the unique positive root below. Then

\[900r^3+781r^2-85=0, \quad \mathcal{L}(p)=[6/5,2+2r].\]

The upper endpoint is approximately $2.5721888003$.

Here $d=(17/25,1/2,5/9)$ and $S=1/17+1/2+4/5=231/170$, so there is no gap. The pair $(1,3)$ forces $q\le 2/5$. In both planes put directions 1 and 3 at $(1,0)$ and direction 2 at $(4/5,3/5)$. The other two inner products are $(1/2)(4/5)$ as required.

\subsection*{The determinant obstruction is attained}

For $t\ge 0$, equation (6) gives $450 \det M(-t)=85-781t^2-900t^3$. This is strictly decreasing, so nonnegativity of the determinant requires $t\le r$. To attain equality set $w_i=1/(d_i+r)$. Since

\begin{equation}M(-r)=\operatorname{diag}(d_i+r)-r e e^T, \quad e=(1,1,1)^T,\end{equation}

a nonzero null vector must be proportional to $w$ by the row equations. Such a vector exists because the determinant vanishes. For each $c=a,b$ we construct three planar vectors of lengths $c_i$ with weighted sum zero using weights $w_i$.

Substitution brackets $r$ strictly between $286/1000$ and $287/1000$. Bounding the reciprocals at these two rational values gives the following open bounds for $1000 c_i w_i$.

\begin{center}
\begin{tabular}{cccc}\hline
$c$ & $i=1$ & $i=2$ & $i=3$\\\hline
$a$ & $(206,208)$ & $(635,637)$ & $(791,793)$\\
$b$ & $(827,829)$ & $(635,637)$ & $(395,397)$\\\hline
\end{tabular}\end{center}

Each row satisfies strict triangle inequalities. Place vectors of lengths $c_i w_i$ head to tail around a triangle and divide vector $i$ by $w_i$. Their Gram matrix annihilates $w$. By uniqueness in (7), the two Gram matrices sum to $M(-r)$. This gives both endpoint witnesses, so \S{}5 constructs phases everywhere between them.

\textbf{Sharp degree.} Modulo $13$ the polynomial becomes $3r^3+r^2+6$. Its values at $0,1,\ldots ,12$ reduce respectively to $6,10,8,5,6,3,1,5,7,12,12,12,4$. This cubic has no root, so it is irreducible. The leading term survives reduction, proving irreducibility over $\mathbb{Q}$. Thus $2+2r$ has degree three. \unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill$\square$

\subsection*{A check in radians at the maximum}

Orienting the second side of each triangle above the horizontal axis gives the following rounded angles. The triangle construction specifies them exactly.

\[(\theta_2,\theta_3) \approx (0.818304,-2.515253), \quad (\phi_2,\phi_3) \approx (2.659661,-2.301998).\]

\section{Symmetry, gaps and critical parameters}

\subsection*{Reversing the three paths}

Take $p=(1/4,1/2,3/4)$. Let $U,V$ be the Gram matrices of the two triples of unit directions in (1), and let $R$ reverse the order. Then $W=(U+R V R^T)/2$ is a Gram matrix of unit vectors $u_i$, possibly in three dimensions. By (1),

\[W_{1 3}=8q/3, \quad W_{1 2}+3W_{2 3}=8q .\]

Hence $\lvert 8q/3\rvert \le 1$ and $(8q)^2\le \lVert u_1+3u_3\rVert ^2=10+16q$. Conversely, choose planar $u_1,u_3$ with that dot product. The second inequality lets us choose a unit $u_2$ with $u_2 \cdot (u_1+3u_3)=8q$. Use this triple in one plane and its reversal in the other. Thus

\begin{equation}\frac{1-\sqrt{11}}{8}\le q\le\frac{3}{8}, \qquad \mathcal{L}(p)=\left[\frac{5}{4},\frac{7+\sqrt{11}}{4}\right].\end{equation}

\subsection*{Equal shares across paths}

Let $p_i=x$ for all $i$, $d=x^2+(1-x)^2$ and $m=\min(x^2,(1-x)^2)$. The eigenvalues $d-q,d-q,d+2q$ give $I=[-d/2,d]$, since one may split $M$ proportionally. A gap occurs exactly when $d>3m$, by \S{}2. At equality $x=\sqrt{2}-1$ or $2-\sqrt{2}$, and zero is feasible. At $x=1/2$, $F$ has a double root $d$ and identical directions attain it.

If $d>3m$, the relevant signs have $s_i^2=m$. On the interior of $I$, $M-s s^T \succ  0$ is equivalent to $s^T M^{-1}s<1$. Inverting along the line spanned by $e$ and its orthogonal complement gives

\begin{equation}s^T M^{-1}s=\frac{3m(d+2q)-q(e^T s)^2}{(d-q)(d+2q)}.\end{equation}

For $q<0$ the maximum uses $(e^T s)^2=9m$, for $q>0$ it uses $m$. Solving the two inequalities, the omitted open interval in $q$ is

\begin{equation}\left(\frac{3m-d}{2},\frac{d-5m+\sqrt{(d-5m)^2+8d(d-3m)}}{4}\right).\end{equation}

\begin{samepage}

For $x=2/3$, the gap is $(-1/9,\sqrt{5}/9)$ in $q$, giving

\[\mathcal{L}(p)=[8/9,2-(2\sqrt{5})/9] \cup [20/9,23/9].\]

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(360,40)
\multiput(137,20)(6,0){24}{\line(1,0){3}}
\linethickness{1.2pt}
\put(10,20){\line(1,0){125}}
\put(282,20){\line(1,0){68}}\put(208,31){\makebox(0,0){open gap}}
\multiput(10,20)(125,0){2}{\circle*{5}}\multiput(282,20)(68,0){2}{\circle*{5}}
\put(10,7){\makebox(0,0){$8/9$}}\put(135,7){\makebox(0,0){$2-2\sqrt{5}/9$}}
\put(282,7){\makebox(0,0){$20/9$}}\put(350,7){\makebox(0,0){$23/9$}}
\end{picture}\end{center}
\end{samepage}

\clearpage

\section{Arithmetic interpretation and scope}

\textbf{Conditional interpretation.} Assume the arithmetic frame of [1] at the trivial Galois level with real adjusted widths, under the frame assumptions of [2, Thm. 1.1] with normalization $\lambda=1$. Sections at wide twists must lie in a full abelian subcategory with exact inclusion and finite nonnegative additive length. Use the cycle and concentration results of [2, Thms. 1.1 and 7.1]. Fix two distinct simple pairs $1/2 \pm  \mathrm{i} \gamma_j$ of zeta zeros with $\gamma_j>0$. Allow unary poles to be reset to keep the adjusted widths zero. No separate constraint on endpoint masses is imposed.

\subsection*{One choice of data on six edges}

Use only these two conjugate pairs. For each $i$, prescribe the positive-frequency entries on the edges $A \to  i$ and $i \to  B$, respectively, as

\begin{equation}(\sqrt{a_i},\sqrt{b_i}), \quad (\sqrt{a_i} \exp(\mathrm{i} \theta_i),\sqrt{b_i} \exp(\mathrm{i} \phi_i)).\end{equation}

Negative-frequency entries are conjugates. To realize (16), use the isolated unit-energy profiles of [1, Cor. 13.11] for the trivial type. Balanced translation $f(t) \mapsto \exp(-s/2) f(t-s)$ multiplies the positive entry by $\exp(\mathrm{i} s \gamma_j)$, as in [1, Ex. 13.12]. Translate each profile separately, scale, then add as in [2, \S{}8]. Disjoint supports in frequency give unit energy on every edge. Conversely any allowed pair of edge packets has these product moduli and some product phases. Subtracting the first path phase in each frequency preserves all differences.

On the four vertices $A,i,B,j$ keep the prescribed edge data and zero adjusted widths. Only degree two can contribute. By [2, \S{}1] each energy is half the sum of squared moduli over both signs, and the cycle weight is minus the sum of real parts of the products along the cycle. The two perfect matchings give $1+1$, and reversal conjugates the other path, so the conjugate pairs contribute

\[-2 \operatorname{Re}(a_i a_j \exp(\mathrm{i}(\theta_i-\theta_j))+b_i b_j \exp(\mathrm{i}(\phi_i-\phi_j))).\]

This yields (1) for the three equal $\ell H^2$ lengths. The full five-vertex graph at zero widths is unbalanced and acyclic by [2, Thm. 7.1]. We treat a restricted case of [2, \S{}9, second question]. Formula (5) is a special case of the boundary decomposition in [3, Prop. 2.3] for the two compact convex bodies of off-diagonal entries, each with connected boundary. Section 5 gives a direct proof here. This note does not reprove the arithmetic inputs.

\end{document}